\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in,headheight=16pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr,microtype}
\definecolor{ink}{HTML}{122F41}
\definecolor{teal}{HTML}{006B63}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
pdftitle={Tensor Geometry of Information Routing: Observation, Architecture, and Representation Complexity}]{hyperref}
\hypersetup{pdfauthor={Zhongpai Gao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\newtheorem{prop}[theorem]{Proposition}
\newcommand{\lead}[1]{\par\smallskip\noindent{\color{teal}\bfseries #1}\enspace}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\norm}[1]{\lVert#1\rVert}

\newcommand{\inner}[2]{\langle #1,#2\rangle}
\newcommand{\obs}{\mathcal E_{\mathrm{obs}}}
\newcommand{\real}{\mathcal E_{\mathrm{real}}}
\newcommand{\grid}{\mathcal E_{\mathrm{grid}}}
\begin{document}
\fancypagestyle{seriesfirst}{\fancyhf{}
\fancyhead[L]{\footnotesize\sffamily\bfseries\color{teal}T3\quad / \quad INFORMATION ROUTING}
\fancyhead[R]{\footnotesize\sffamily\bfseries\color{teal}3 OF 8}
\fancyfoot[R]{\small\sffamily\bfseries\color{ink}\thepage}
\renewcommand{\headrulewidth}{.35pt}}
\thispagestyle{seriesfirst}
\noindent{\LARGE\bfseries\color{ink}Tensor Geometry of Information Routing\par}
\vspace{4pt}
\noindent{\Large\bfseries\color{ink}Observation, Architecture, and Representation Complexity\par}
\vspace{4pt}
\noindent{\large\color{ink}Zhongpai Gao\hfill\small\sffamily\href{https://gaozhongpai.github.io/TensorGeometry/}{gaozhongpai.github.io/TensorGeometry/}\par}
\medskip
\noindent\textbf{Abstract.}
How many channels can one target require if we may rearrange
every output? Orthogonal mixtures of $N=d^2$ Gaussian products
agree at every linear observation with unrestricted decoding.
With two prescribed routes, the full-input width for a fixed
positive gain ranges from one to order $N$. The hard target is
rational and generated deterministically in exponential time.
This real bound permits learned input mixing and any output
permutation. The modular test keeps the inputs fixed.
The efficient Walsh example instead has the linear width scale and exact full-input curve $\min(1,w/d)$.
For typical targets, $k$ readings and width $w$ retain order
$\min\{k^2,kw,w+\log N\}/N$. A scalar construction matches all
input interaction matrices through any prescribed order.

\section{What can a measurement curve predict?}
A prediction head combines two feature vectors $x,y\in\R^4$. It sees all eight independent standard normal coordinates and must output sixteen scores. A
single channel can form all products $x_i y_j$ by multiplying one feature per row by one per column. Now mix the scores by an orthogonal matrix. For
example, the first new score is $(x_1y_1+x_2y_2+x_3y_3+x_4y_4)/2$.\par This change of coordinates is reversible. Yet for the full set of scores in
Section~\ref{sec:explicit}, a one-channel head loses at least $3/4$ of the output energy, even with the best ordering. Four channels recover every score.
\par In TG \cite[Theorem~9]{tg}, two tasks must agree on a layout. Here one task chooses its own. Compare free decoding $\obs(k)$ with the loss
$J_U(k,w)$ for two routes, learned input mixing and a bias. Both divide mean squared error by $N$.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Question & Answer & Section\\
\midrule
What fraction of energy can $k$ readings retain?
& $\dfrac{k^2+\min(k,2d-k)}{4d^2}$ & \ref{sec:curve}\\[6pt]
What if the two output axes are fixed? & Explicit crossing boundary & \ref{sec:fixed}\\
What if all output coordinates can move? & Typical real width $\Theta(d^2)$ & \ref{sec:real}\\
Can the readings be learned too? & Joint retention bounds & \ref{sec:joint}\\
Can modular lifts evade that argument? & A separate residue bound & \ref{sec:mod}\\
Can one remove the vector output? & Scalar degree $2r+1$ & \ref{sec:share}\\
Is there a direct formula for a hard target? & Exact linear width & \ref{sec:explicit}\\
Can one avoid Haar sampling? & Rational rotation sequence & \ref{sec:det}\\
\bottomrule
\end{tabular}
\end{center}

\lead{What may the reader change?}
A free output rotation would undo the vector separation. A
permutation may not. The real reader can learn its input mixing.
Section~\ref{sec:mod} tests fixed inputs. T4 studies exact recovery
with modular lifts. The scalar comparison fixes the input groups.
\clearpage
\section{The complete observation curve}\label{sec:curve}
Set $N=d^2$, $z=(x,y)$, and let $U\in O(N)$ have rows indexed by
$(i,j)$ and columns by $(k,l)$. Write
\[
 F_U(z)_{kl}=\sum_{i,j}U_{ij,kl}x_i y_j,\qquad
 B_U(P)=\frac1N\E\norm{F_U-\E[F_U\mid Pz]}^2 .
\]
The products are orthonormal in $L^2$, so $\E\norm{F_U}^2=N$.
Use the normalized symmetric Hermite coefficients of $F_U/\sqrt N$.
Their Gram $R_s$ keeps $s$ input slots and contracts all other
indices, including the output, as in \cite[Section~II]{indices}.
\begin{theorem}[Observation invariance]\label{thm:obs}
Every $U$ has the same $R_1,R_2$ and the same loss at each orthogonal
projection $P$. For $0\le k\le 2d$,
\[
 \boxed{\displaystyle \obs(k)=\min_{\rank P=k} B_U(P)
   =1-\frac{k^2+\min(k,2d-k)}{4d^2}.}
\]
\end{theorem}
\begin{proof}
Write $F_U=U^\top F_I$ in vector coordinates. For each fixed $P$,
the residual of the optimal decoder is
$U^\top(F_I-\E[F_I\mid Pz])$. Orthogonality preserves its squared
norm pointwise. Likewise the output contraction cancels $UU^\top$.
For $I$ the coefficient vectors before normalization are
\[
 s_{ij}=(e_i\otimes e_{d+j}+e_{d+j}\otimes e_i)/\sqrt2.
\]
Thus $R_2=N^{-1}\sum_{ij}s_{ij}s_{ij}^\top$. Tracing out the
second slot leaves half the mass of each term on each of its two
coordinates, giving $R_1=I_{2d}/(2d)$. For completeness, write $P$ with
diagonal blocks $A,B$ and upper block $C$. Conditional expectation
projects each centered quadratic onto $P^{\otimes2}$ by Gaussian
independence. Summing $\langle s_{ij},P^{\otimes2}s_{ij}\rangle$
gives $\operatorname{tr}A\operatorname{tr}B+\|C\|_F^2$ before
division by $N$. The product is at most $k^2/4$.
The off-diagonal blocks of $P,I-P$ are $C,-C$, so $\rank C\le
\min(k,2d-k)$. Since $CC^\top=A-A^2\preceq I/4$, this gives
$\|C\|_F^2\le\min(k,2d-k)/4$.
The projections below attain both bounds, recovering
\cite[Appendix~A]{tg}.
\end{proof}

\lead{The input to the routing problem.}
We record the optimizer from that calculation for use in
Section~\ref{sec:joint}. For $k\le d$ take the first $k$ pairwise
sums $(x_i+y_i)/\sqrt2$. For $k>d$ take the orthogonal complement
of the first $2d-k$ sum directions. If $Pz=(a,b)$ and $C$ is the
upper-right block of $P$, the optimal table in the original order
is $ab^\top-C$. A free decoder can multiply its vectorization by
$U^\top$. Our width budget charges the work needed to realize
the resulting quadratic functions, even at $k=2d$.

\clearpage
\section{Two routes with fixed output labels}\label{sec:fixed}
Let $\mathcal X_{m,v}$ consist of all real tables
\begin{equation}\label{eq:routes}
 X_{ij,kl}=\sum_{a=1}^m A^a_{ij}B^a_{kl}
        +\sum_{c=1}^v C^c_{il}D^c_{jk}.
\end{equation}
We charge total width $w=m+v$ across the cuts $ij\mid kl$ and
$il\mid jk$ of \cite[Appendix~B]{tg}. The least such width for
exact synthesis is the two-factor partial transpose rank
\cite[Lemma~3.5]{pt}. Real factors have no norm or precision bound.

The real model returns $X$. In the grid model of Feng \cite[Eq.~14.2]{feng}
we require $2^bX$ integral and return $X+2^qL$ for arbitrary
integer $L$, with integers $b\ge0$, $q\ge1$. Representatives may
even depend on the target. The grid acts on the unnormalized table
before the common energy normalization. For either returned table $Y$,
\[
 \frac1N\E\norm{F_U-F_Y}^2=\frac1N\norm{U-Y}_F^2
\]
by orthonormality. Denote the infima by $\real,\grid$, with arguments
$(U;m,v)$ and $(U;m,v;b,q)$, respectively. A superscript $\Pi$
allows an arbitrary permutation of the $N$ columns of $Y$.

\begin{prop}[The explicit crossing example]\label{prop:feng}
Let $I_{ij,kl}=\delta_{ik}\delta_{jl}$ and
$S_{ij,kl}=\delta_{il}\delta_{jk}$. One second-route channel realizes
$S$ exactly. With fixed labels, $d=2^n$, $m,v\ge1$,
$m\le d^{\rho+o(1)}$, $v\le d^{\sigma+o(1)}$ and $b/q$ bounded,
\[
 \rho,\sigma\ge0,\quad \rho^2+\sigma^2<4
 \quad\Longrightarrow\quad \grid(I;m,v;b,q)\longrightarrow1 .
\]
Every point of the nonnegative boundary arc admits exact fits with
these exponent budgets, including subpolynomial factors.
\end{prop}
\begin{proof}
Take $C_{il}=\delta_{il}$ and $D_{jk}=\delta_{jk}$ for $S$.
For $I$, $\|I-Y\|_F^2/N=(\|I-Y\|_F/\|I\|_F)^2$.
The grid and fixed labels are precisely those of
\cite[Theorem~14.3]{feng}. Squaring its nonnegative infimum
preserves the limit and the exact construction \cite{euclid}.
\end{proof}

\lead{What a free permutation changes.}
Swapping $k,l$ turns $S$ into $I$, so this separation disappears
under $\Pi$. A free orthogonal output map would erase any distinction
between equal full input Grams. Matching output vectors with the same
inner products defines an isometry on their spans, which extends
orthogonally in a common output space.

\clearpage
\section{Allowing every output permutation}\label{sec:real}
We use the uniform (Haar) distribution on $O(N)$. The next result is
a statement about a set of targets of probability tending to one.
The target can be chosen before any weights or permutations.

\begin{theorem}[Typical width with free relabeling]\label{thm:real}
Let $U$ be Haar orthogonal, $d\to\infty$. For any $w=o(N)$,
\[
 \min_{m+v\le w}\real^\Pi(U;m,v)\ \longrightarrow\ 1
 \qquad\text{in probability}.
\]
More precisely, for each fixed $0<\eta<1$, with probability tending
to one, the least width giving squared error at most $1-\eta$
lies between $c_\eta N$ and $N$, where $c_\eta>0$.
The upper bound holds for every target. The same observation
curve includes $S$, of width one.
\end{theorem}

\lead{The proof in two steps.}
A direction fixed in advance has small correlation with $U$.
A low-degree parameterization has few distinguishable directions
even if its coefficients are unbounded or its two terms nearly
cancel. We prove both estimates to track their dimension dependence.

\begin{lemma}[One direction]\label{lem:haar}
For $\norm V_F=1$, $N\ge2$, $t>0$,
\[
 \Pr\{|\inner{U}{V}_F|\ge t\}\le4\exp(-Nt^2/16).
\]
\end{lemma}
\begin{proof}
Split the rows into two sets of size at most $\lceil N/2\rceil$.
Within either set expose only its own rows, one at a time.
By invariance the next row is uniform on the unit sphere in
the remaining orthogonal complement, of dimension $h\ge N/2$.
For a uniform direction $\theta$ in dimension $h$,
\[
 \E\inner{\theta}{a}^{2j}
 =\norm a^{2j}\frac{(2j-1)!!}{h(h+2)\cdots(h+2j-2)} .
\]
This follows by separating the length and direction of a standard
Gaussian and integrating its radial density. Odd moments vanish.
The exponential moment at $\lambda$ is thus at most
$\exp(\lambda^2\norm a^2/(2h))$.
Project each corresponding row of $V$ onto the remaining space
and iterate the conditional bound. Each partial sum has exponential
moment at most $\exp(\lambda^2/N)$, since the squared row norms
sum to at most one. The probability of absolute value at least
$t/2$ is at most $2\exp(-Nt^2/16)$ by optimizing $\lambda$.
One of the two partial sums must reach this threshold.
\end{proof}

\clearpage
\begin{lemma}[Directions of a quadratic image]\label{lem:cover}
Let $f:\R^p\to\R^M$ have polynomial coordinates of degree at most
two, $p\ge1$. For each fixed $0<\delta<1$ the directions
$f(a)/\norm{f(a)}$ for $f(a)\ne0$ have a $\delta$-net up to sign
of size at most $\exp(C_\delta p)$, independently of $M$.
\end{lemma}
\begin{proof}
Pack $L$ unit directions $u_i$ separated by at least $\delta$
even after sign changes. Then $|\inner{u_i}{u_j}|\le1-\delta^2/2$
for distinct indices. The Gram matrix of the $t$th tensor powers
has rank at most $R=\binom{p+2t}{p}$, since before row normalization
all their entries are polynomials of degree at most $2t$ in the same
$p$ variables. The trace bound on rank gives
\[
 L^2\le R\{L+L(L-1)e^{-t\delta^2}\}.
\]
Choose $t=\lceil Kp\rceil$ with
$K\delta^2\ge\log(2e(3+2K))$, possible for fixed $\delta$.
Then $R\le[e(3+2K)]^p$ and $Re^{-t\delta^2}\le1/2$,
so $L\le2R$. Greedy packing terminates with a net.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:real}]
The zero table has error one. If the infimum is at most $1-\eta$,
some nonzero table after permutation has squared error below
$1-\eta/2$. Minimizing along its real line shows that its direction
has absolute inner product at least $\sqrt{\eta/2}$ with
$U/\sqrt N$. Use Lemma~\ref{lem:cover} with
$\delta=\sqrt{\eta/2}/2$ and $p=2Nw$ in \eqref{eq:routes}.
After padding to total width $w\ge1$ there are $w+1$ splits and
at most $N!$ permutations. A net direction has absolute correlation
at least $\delta$. Lemma~\ref{lem:haar} and a union bound give
\[
 4(w+1)N!\exp\{2C_\delta Nw-\delta^2 N^2/16\}
\]
as an upper bound on the probability of the event. It vanishes
for $w\le c_\eta N$ and sufficiently small fixed $c_\eta$.
Finally any $N$-by-$N$ table factors across the first cut using
at most $N$ channels.
\end{proof}

The proof also allows a fixed family of $\exp(o(N^2))$ orthogonal
output transformations. Each simply gives another image of the net.
There is no comparable conclusion for the entire orthogonal group.

\lead{An exact four-output example.}
With unmodified inputs and one real channel even the best output
permutation can leave positive error. Set $d=2$, $v=(1,2,3,4)^\top$,
$U=I-vv^\top/15$. This reflection has the same observation curve
as $S$. The best retained fraction is exactly $29/36$.
Indeed for $15U$ the first cut always has squared top singular
value $225$. On the second cut reorder columns and reshape with
rows $(i,l)$ and columns $(j,k)$. Label the columns of the original
table $0,1,2,3$ in lexicographic order. Flipping the two binary
output indices independently is a row or column permutation of the
reshaping, so we can put label zero first. Direct expansion of
$\det(xI-M^\top M)$ for the six reshaped matrices $M$ gives
\[
\begin{array}{cl}
0123 &(x-169)(x-221)^2(x-289)\\
0132 &(x^2-450x+47000)^2\\
0213 &(x-4)^2(x-446)^2\\
0231 &(x-40)(x-80)(x-260)(x-520)\\
0312 &(x-5)(x-25)(x-145)(x-725)\\
0321 &(x^2-450x+29825)^2 .
\end{array}
\]
Each spectrum sums to $900=\|15U\|_F^2$. The best rank-one fit captures $725$.
This finite witness does not by itself give a hard asymptotic family.

\clearpage
\section{Choosing the readings and the network together}\label{sec:joint}
Suppose a designer may choose both which $k$ directions to measure
and how the network will use them. Let $J_U(k,w)$ be the infimum
of the relative mean square loss over the real predictors
\[
  z\longmapsto h+\Pi F_X(a,b),\qquad (a,b)=Lz,\quad
  \rank L\le k,\quad X\in\bigcup_{m+v\le w}\mathcal X_{m,v}.
\]
Here $L$ is $2d$ by $2d$, $h$ is any constant output and $\Pi$
is any output permutation. A rank-$k$ linear map is exactly a
choice of $k$ readings followed by linear recombination, allowing
unused readings. A constant output implements the conditional
covariance correction. These pre- and postprocessing operations
are free. Take $1\le w\le N$ and let $H(k)=1-\obs(k)$.

\begin{theorem}[Joint budgets]\label{thm:joint}
For every $k$, $J_S(k,1)=\obs(k)$. For every $U$, put
\[
 r(k)=
 \begin{cases}
 k(k+1)/2 & k\le d,\\
 d^2-\binom{2d-k}{2} & k>d .
 \end{cases}
\]
Then $J_U(k,w)=\obs(k)$ for $w\ge r(k)$. At all budgets,
\[
 \tfrac12\min\{H(k),w/N\}\ \le\ 1-J_U(k,w)\ \le\ H(k).
\]
For Haar $U$, with probability tending to one, simultaneously
at all budgets,
\[
 \boxed{\quad 1-J_U(k,w)\ \asymp\
       \frac{\min\{k^2,kw,w+\log N\}}{N}.\quad}
\]
Here $\asymp$ uses absolute constants and $\log$ denotes the natural
logarithm. With fixed output labels the numerator is
$\min\{k^2,w\}$ instead. The threshold $r(k)$ is sufficient.
It need not be the minimum width.
\end{theorem}

\begin{proof}
No decoder beats the conditional mean. For $S$ use the optimizing
projection from Theorem~\ref{thm:obs}, form $ba^\top$ with one
channel, and subtract the transposed cross covariance. For general
$U$ the conditional mean is an orthogonal mixing of
$ab^\top-C$. If $k\le d$, $a=b$ is supported on $k$ coordinates.
The product matrix takes values in a space of dimension $k(k+1)/2$.
For $k>d$ we have $a_i=-b_i$ on the first $2d-k$ coordinates
of the complementary construction. That square block of the
product is symmetric, which removes $\binom{2d-k}{2}$ dimensions.
\clearpage
Use one first-route channel per basis coordinate of the product
matrix in this space. Each coordinate is linear in the entries of
$ab^\top$ and its output vector can include the mixing by $U$.
The bias supplies the constant term. This proves sufficiency.

For $k=0,1$ the first claims suffice. For $k\ge2$ read
$\lfloor k/2\rfloor$ coordinates of $x$ and $\lceil k/2\rceil$ of
$y$. Choose the smaller of $w$ and $\lfloor k^2/4\rfloor$ distinct
observed products. Each costs one first-route channel and contributes
$1/N$ of the energy because the corresponding rows of $U$ are
orthonormal. Since $\lfloor k^2/4\rfloor\ge NH(k)/2$, this gives
the claimed lower estimate on retention.

\lead{Controlling all trained linear maps.}
Project the predictor in $L^2$ onto the span of $x_i y_j$ in each
output. This only improves the fit. Before permutation its coefficient
at $(i,j)$ in output $o$ is
\[
 \sum_{a,b=1}^d X_{ab,o}
 (L_{a,i}L_{d+b,d+j}+L_{a,d+j}L_{d+b,i}).
\]
It has degree at most four in $p=2Nw+4N$ parameters. Relax the
rank constraint on $L$. Lemma~\ref{lem:cover} applies with $2t$
replaced by $4t$. We record the scale dependence. For $\delta=2^{-j}$
take $t=\lceil100p\delta^{-4}\rceil$. Then
$R\le[e(1+4t/p)]^p$, $Re^{-t\delta^2}<1/2$.
Adding both signs, the $N!$ permutations and the $w+1$ splits
gives a net $\mathcal N_j$ for the unit directions with
\[
 \log|\mathcal N_j|\le C_0[p(j+1)+N\log N],\qquad j\ge1 .
\]
Here and below $C_i$ are absolute constants. Empty images may
be dropped. Set $\mathcal N_0=\{0\}$. For each direction $v$ take
nearest points $v_j$ in these nets. Then $v_j\to v$ and
$\norm{v_j-v_{j-1}}\le 3\cdot2^{-j}$, including $j=1$.
For each nonzero difference between the two nets apply
Lemma~\ref{lem:haar} to its normalization. With
$D_j=p(j+1)+N\log N$, a union bound gives
\[
 |\inner{U}{v_j-v_{j-1}}_F|
 \le 3\cdot 2^{-j} C_1\sqrt{D_j/N}
\]
for all successive approximants, except on an event of probability
at most $4e^{-D_j}$ at level $j$, on choosing
$C_1^2/16\ge2C_0+1$.

\clearpage
Sum the failure bounds over $j\ge1$ and $1\le w\le N$ to get
$o(1)$. Since $\sum_{j\ge1}2^{-j}\sqrt{j+1}<\infty$, telescoping gives
\[
 \sup_v|\inner{U/\sqrt N}{v}_F|
       \le C_2\frac{\sqrt{p+N\log N}}{N}.
\]
Minimizing over the scalar multiple of every direction bounds the
explained fraction by the square of this expression. The relaxation
already covers all $k$. Without permutations we can use
$D_j=p(j+1)$ throughout. This proves the fixed-label assertion
since $k^2/(4N)\le H(k)\le k^2/(2N)$ for $k\ge1$.

\lead{A second upper bound when readings are scarce.}
Take $k\ge1$ and denote the readings by $s=Rz\in\R^k$.
Allow a larger family of predictors. Each first-route channel
supplies an arbitrary quadratic form in $s$ multiplied by an
arbitrary vector in $\R^N$. Each second-route channel supplies,
at each output separately, a product of two arbitrary linear forms
in $s$. This absorbs any output permutation without listing it:
the first-route vector can be permuted and the second-route
factors can be chosen afresh at every output. The number of real
parameters is at most
\[
 2dk+w(k^2+N+2kN)\le C_3wkN .
\]
After projecting onto the mixed products the coefficients are
polynomials of degree at most four in these parameters, including
$R$. The same argument with no permutations, padding each route
to $w$ channels, bounds retention by $C_4wk/N$. The failure
probabilities still sum to $o(1)$ over all $k,w$ since even the
smallest parameter budget used for the nets is at least $N$.
Along with the observation ceiling this proves the upper bound.

\lead{How a free permutation can help.}
We construct a list of output templates with every sign pattern
on a small rectangle of measured products. A permutation then
sends these templates to columns of $U$ with matching signs.
The templates must be repeated often enough to serve a positive
fraction of all columns. We first verify that a typical orthogonal
target has enough columns of each kind.

Let $u=\lfloor(\log_2 N)/8\rfloor$. For positive $a,b$ with
$t=ab\le u$, restrict $U$ to the $t$ rows
$[a]\times[b]$. The restricted matrix has the distribution of
$W=(ZZ^\top)^{-1/2}Z$, where $Z$ is $t$ by $N$ with independent
standard normal entries. Indeed $W$ has orthonormal rows and
its distribution is invariant under right orthogonal transformations,
which uniquely specifies the uniform law by averaging over the group.

\clearpage
The polar correction is small. Applying $(\sqrt x-1)^2\le(x-1)^2$
to the squared singular values gives
\[
 \E\norm{W-Z/\sqrt N}_F^2
 \le \E\norm{ZZ^\top/N-I}_F^2=t(t+1)/N .
\]
The last identity sums the variances of the diagonal and
off-diagonal entries. By Markov's inequality the difference has
norm at most $N^{-1/4}$ except with probability $O(u^2/\sqrt N)$.

Call a Gaussian column good if its absolute entries sum to at
least $t/4$. Its probability is at least $1/4$: the sum has
mean $t\sqrt{2/\pi}$ and second moment at most $t^2$, so
Cauchy--Schwarz on the good event suffices. Signs are uniform
independently of magnitudes. For each pattern the number of good
columns with that pattern has mean at least $N/(4\cdot 2^t)$ and
variance at most the mean. By Chebyshev and a union bound, every
pattern gets at least $N/(8\cdot 2^t)$ good columns except with
probability at most $16\cdot 4^t/N$. Both failure bounds sum to
$o(1)$ over the at most $u^2$ rectangles. We need no common
coupling of these Gaussian matrices: each bound concerns the
existence of a fit to the corresponding rows of $U$.

\lead{Realizing the templates.}
Read $x_1,\ldots,x_a$ and $y_1,\ldots,y_b$, zeroing all other
coordinates. For each of the $2^t$ sign patterns assign
$\lfloor d/(8\cdot2^t)\rfloor$ distinct values of the second
output label $l$, and put the template $\sigma_l$ equal to zero
at unused labels. The first output label is unrestricted.
With $b$ second-route channels set
\[
 C^c_{il}=\sigma_l(i,c)\quad(i\le a),\qquad
 D^c_{jk}=\mathbf1_{\{j=c\}},\qquad 1\le c\le b ,
\]
extending $C$ by zero elsewhere. Thus each nonzero column of
the realized table is one sign pattern on the chosen rectangle.
The number per pattern is $d\lfloor d/(8\cdot2^t)\rfloor$,
between $N/(16\cdot2^t)$ and $N/(8\cdot2^t)$ for all sufficiently
large $N$ since $2^t\le N^{1/8}$. Use a permutation to match
these columns injectively to good Gaussian columns of the same
signs. Fill the remaining positions with zeros.

\clearpage
The restricted permuted table $V$ satisfies
$\norm V_F\le\sqrt{Nt}$ and
\[
 \inner{Z/\sqrt N}{V}_F\ge t\sqrt N/64,\qquad
 \inner{W}{V}_F\ge t\sqrt N/64-N^{-1/4}\sqrt{Nt}
                \ge t\sqrt N/128
\]
for sufficiently large $N$. Choosing the best scalar multiple
in the network retains at least
$\inner{W}{V}_F^2/(N\norm V_F^2)\ge t/(128^2 N)$.
Thus the construction uses $a+b$ readings and $b$ channels.

For $k\ge2$ write $h=\lfloor k/2\rfloor$, take
$b=\min(h,w,u)$ and $a=\min(h,\lfloor u/b\rfloor)$.
Then $a+b\le k$ and $ab\ge\frac12\min(h^2,hw,u)$.
Indeed if $b=u$ we have $a=1$, and otherwise use
$\lfloor u/b\rfloor\ge u/(2b)$.
This gives a constant times $\min(k^2,kw,\log N)/N$.
The coordinate construction already gives a constant times
$\min(k^2,w)/N$. Taking the better of the two proves the claimed
order since $\max(w,\log N)\ge(w+\log N)/2$ and $kw\ge w$.
The cases $k=0,1$ follow from the exact curve.
\end{proof}

\lead{Example.}
Take $k=d$ and $w=\lfloor d^{6/5}\rfloor$.
The reordered outer product retains $(1+1/d)/4$ of the energy.
The typical mixed target retains order $d^{-4/5}$, even though the
two tasks have the same unrestricted loss at every projection.
Increasing $k$ to $2d$ makes the first task exact but does not
change the order for the second task. At $k=2d,w=1$, free
permutations improve typical retention from order $1/N$ to
order $(\log N)/N$. Neither fraction stays positive.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Readings and width & Fixed labels & Free relabeling\\
\midrule
$k=2d,\ w=1$ & $1/N$ & $(\log N)/N$\\
$k=\lfloor\sqrt{\log N}\rfloor,\ w=1$ & $1/N$ & $\sqrt{\log N}/N$\\
$k=d,\ w=d$ & $1/d$ & $1/d$\\
\bottomrule
\end{tabular}

\smallskip
Typical retained fractions up to constant factors, as $d\to\infty$.
\end{center}

\lead{One reading separates two conventions.}
For the swap target, $k=w=1$ retains $1/(2d^2)$ by
Theorem~\ref{thm:joint}. In T4~\cite{arithmetic} a bilinear output depending
only on $a^\top x+b^\top y$ vanishes. If $a\ne0$, setting $y=0$
covers the whole range and gives zero, and otherwise set $x=0$.
The grid in Section~\ref{sec:mod} also acts on the original table.
A learned map $L$ need not preserve this grid.

\clearpage
\section{When the final score is modular}\label{sec:mod}
Adding arbitrary multiples of a modulus can change the direction of
a table completely. The preceding net controls the table before this
operation. To handle the operation itself we count the residues
of integral evaluations of a polynomial map.

\begin{lemma}[Counting the final residues]\label{lem:res}
Let $f:\R^p\to\R^M$ have degree at most $D$ in each coordinate
polynomial (total degree), and let $h\ge1$ be integral. The number
of distinct vectors modulo $2^h$ among the values
$f(a)\in\Z^M$ is at most
\[
 \boxed{\displaystyle \binom{p+DM(2^h-1)}{p}.}
\]
No integrality of $a$ or of the coefficients of $f$ is assumed.
\end{lemma}
\begin{proof}
For integer $u$, the parity of $\binom{u}{2^j}$ is bit $j$ of
$u\bmod 2^h$ for $0\le j<h$. Indeed in the formal power series
ring over the two-element field,
$(1+z)^{2^h}=1+z^{2^h}$. Thus modulo $z^{2^h}$ the expansion of
$(1+z)^u$ depends only on the residue, even for negative $u$
since $1+z$ is invertible. Expanding the nonnegative representative
in binary proves the assertion by multiplying the factors
$1+z^{2^j}$. This is the binary Lucas identity \cite{lucas}.

For each attained residue vector choose one real preimage. For a
prescribed pattern, form a polynomial by multiplying, over all
coordinates $i$ and bits $j$, the factor
\[
 \binom{f_i(a)}{2^j}\quad\text{for bit one},\qquad
 1-\binom{f_i(a)}{2^j}\quad\text{for bit zero}.
\]
Here $\binom{u}{l}=u(u-1)\cdots(u-l+1)/l!$.
The total degree is at most $DM\sum_{j<h}2^j=DM(2^h-1)$.
At the chosen points all evaluations are integers and the square
evaluation matrix is the identity modulo two. Its determinant is
odd, so the polynomials are linearly independent over the reals.
Counting monomials proves the claim.
\end{proof}

The parity argument applies to the final table even when two
nonintegral banks cancel exactly onto the grid. Counting quantized
parameters instead would impose an extra restriction on the model.

\clearpage
\begin{theorem}[Grid separation after arbitrary permutations]\label{thm:grid}
Let $U$ be Haar orthogonal. For integral $b\ge0$, $q\ge1$ and
$1\le w\le N$, possibly depending on $N$, suppose
\[
 w\big(1+b+\log(N/w)\big)=o(N).
\]
Then $\min_{m+v\le w}\grid^\Pi(U;m,v;b,q)\to1$ in probability,
uniformly in $q$. In particular for $b=\lceil\log_2 d\rceil+s_d$
with $s_d\to\infty$ and $s_d=O(\log d)$, the least width for a
fixed improvement $0<\eta<1$ is between $c_\eta N/(1+b)$ and $N$
with probability tending to one. Its exponent in $d$ is two.
\end{theorem}
\begin{proof}
It suffices to allow $q=1$, since all the other allowed shifts
are multiples of two. For each split apply Lemma~\ref{lem:res}
to $2^b X$ with $M=N^2$, $D=2$, $p=2Nw$, $h=b+1$.
After permutations there are at most
\[
 L=(w+1)N!\binom{p+2N^2(2^{b+1}-1)}{p}
\]
possible residue tables. Using $\binom{a}{p}\le(ea/p)^p$ yields
$\log L=O(N\log N+Nw[1+b+\log(N/w)])$.

With probability tending to one all entries of $U$ have magnitude
below $1/4$, by Lemma~\ref{lem:haar} and a union bound. For each
residue class of each score modulo two, keep its representative
in $[-1/2,1/2]$ if present, and otherwise write zero. The resulting
table depends only on the residues. On the stated event its distance
to $U$ is no larger than that of any lift. In the first case the
kept representative is nearest. In the second, every lift is farther
from the target entry than zero is.

For squared error below $1-\eta/2$, one of the at most $L$ nonzero
directions thus has absolute correlation at least $\sqrt{\eta/2}$
with $U/\sqrt N$. The probability is bounded by
$4N^2 e^{-N/256}+4L e^{-\eta N^2/32}$. This tends to zero under
the hypothesis, and also for $w\le c_\eta N/(1+b)$ with sufficiently
small $c_\eta$, since $c\log(1/c)\to0$.
For the upper bound round $U$ entrywise to mesh $2^{-b}$, factor
the result in the first bank and use zero shift. The relative
squared error is at most $N2^{-2b}/4\to0$ in the stated regime.
\end{proof}

For example, $b=q=2\log_2 d$ at powers of two gives a dense model
with vanishing error. Thus the lower bound at these precisions
cannot be explained solely by coarse rounding of the target.

\clearpage
\section{Scalar tasks with identical higher interactions}\label{sec:share}
We now remove the vector output. Fix $r\ge1$ and put $t=r-1$,
$L=2t+1$. Choose a prime $Q>\max(d,L)$ and distinct evaluation
points $\gamma_1,\ldots,\gamma_L$ in $\mathbb F_Q$.
Identify the $d$ labels with distinct field elements. For a label $k$
and a mask $\alpha\in\mathbb F_Q^t$ write
\[
 K(k,\alpha)_a=k\gamma_a^t+\sum_{j=0}^{t-1}\alpha_j\gamma_a^j,
 \qquad 1\le a\le L .
\]
For $t=0$ this is the single symbol $k$. The field only indexes real
coordinates. Use independent standard Gaussian blocks $x,y$ of size
$d$ and $Z_1,\ldots,Z_L$ of size $Q^2$. Write
$Z[K,H]=\prod_{a=1}^L Z_{a,K_a,H_a}$.
For every $U\in O(N)$ define the scalar target
\begin{equation}\label{eq:lift}
 G_U=\frac1{\sqrt N Q^t}
 \sum_{i,j,k,l}\sum_{\alpha,\beta\in\mathbb F_Q^t}
 U_{ij,kl}\,x_i y_j\, Z[K(k,\alpha),K(l,\beta)] .
\end{equation}

\begin{theorem}[Matching through order $r$]\label{thm:scalar}
The $G_U$ are unit-energy scalar polynomials of pure Hermite degree
$2r+1$. For every $s\le r$ their symmetric input matrices $R_s$
coincide entry by entry for all orthogonal $U$.
\end{theorem}
\begin{proof}
Each monomial uses one variable per block. Interpolation from any
$t+1$ evaluations determines the label and mask. Thus the displayed
monomials are distinct and orthonormal, giving squared norm
$Q^{2t}\norm U_F^2/(NQ^{2t})=1$.

First keep the blocks in their given order. The normalized code
vector for $(k,l)$ is the equal sum over its $Q^{2t}$ mask pairs
with amplitude $Q^{-t}$. These vectors are orthonormal. On any
$a\le t$ retained share blocks the partial trace of an outer
product of two code vectors is zero for distinct labels and is
$I/Q^{2a}$ for identical labels. In fact the discarded blocks
determine both polynomials, so only identical words survive.
The retained evaluations of each polynomial are uniform because
the first $a$ mask columns form an invertible Vandermonde matrix.
This also covers $a=0$.

\clearpage
If at least one of $x,y$ is kept, at most $r-1=t$ share blocks
are kept. The preceding trace rule leaves on the two input blocks
the matrix $UU^\top/N=I/N$, further traced if necessary, tensored
with the uniform share matrix. If neither is kept, tracing both
gives the code image of $U^\top U/N=I/N$, independent of $U$ even
before any share is discarded.

Finally map each ordered word to its normalized symmetric word
in the direct sum of the Gaussian blocks. For any $s$ retained
slots the reduced matrix is the orthogonal direct sum over choices
of $s$ blocks of the ordered reductions just computed, each embedded
in normalized symmetric words with weight $1/\binom{2r+1}{s}$.
For $n=2r+1$ distinct blocks, exactly $s!(n-s)!$ of the $n!$
permutations retain a given subset. The remaining block sets
are orthogonal for distinct subsets, so tracing them kills every
cross term between subsets.
This proves equality of the full symmetric matrices.
\end{proof}

\subsection{Which scalar networks are compared?}
Allow a coefficient table on \emph{all} strings $K,H\in\mathbb F_Q^L$,
with the same two routes as before,
\[
 W_{ij,KH}=\sum_{a=1}^m A^a_{ij}B^a_{KH}
                +\sum_{c=1}^v C^c_{iH}D^c_{jK}.
\]
The network returns the polynomial with coefficients $W$ on
$x_i y_j Z[K,H]$, divided by $\sqrt N Q^t$. In the grid version
apply the grid and lift to $W$ before this fixed division.
Feature tables can use any entries, including on invalid words.
The width only counts the two types of products. Table storage
and the cost of building the Gaussian monomials are not charged.

We will also allow a stronger version of this network. At each
mask pair $(\alpha,\beta)$ it may independently permute the $N$
valid columns $(K(k,\alpha),K(l,\beta))$ after producing the scores.
The mask sets are disjoint by interpolation. Leave invalid columns
untouched. This explicit permission models relabeling within each
copy of the original table. It does not allow an arbitrary rewiring
of the input variables, nor movement between different mask pairs.

\clearpage
\begin{theorem}[Exact transfer of the width problem]\label{thm:transfer}
At every $(m,v)$ the infimal scalar squared error for $G_U$ equals
the corresponding vector routing error for $U$. This holds with real
scores and with grid scores at each $(b,q)$, both for fixed labels
and for the mask-dependent permutations just defined (compared
with $\Pi$ in the vector problem).
\end{theorem}
\begin{proof}
Fix a mask pair and restrict the slots $K,H$ to its two lists of
$d$ strings. The two products restrict to the two products in
\eqref{eq:routes}. The grid and lift are preserved entrywise.
Within this slice any allowed permutation is an ordinary output
permutation. By orthonormality the total squared error is the average
of the $Q^{2t}$ relative squared errors of these slices plus the
nonnegative contribution from invalid strings. Each slice pays at
least the vector infimum.

Conversely take any vector fit and copy each factor using the label
decoded from its string, ignoring the mask. Extend a factor by zero
if any string it reads is invalid. Every term reads both strings
across its two factors, so invalid pairs give zero. Copy the lifts
on valid entries and use zero elsewhere. When allowed, repeat the
same permutation on each slice. All slice errors now agree and
there is no invalid contribution. Take infima.
\end{proof}

\begin{cor}[Scalar separation]\label{cor:sep}
For every fixed $r\ge1$ there are two sequences of scalar tasks
of degree $2r+1$ matching through order $r$. One is exact with a
single channel. With the mask-dependent permutations allowed, the
other has error tending to one for every width $O(d^{2-\xi})$
with fixed $0<\xi<2$, in both the real model and the grid model
with $b=q=2\log_2 d$ along powers of two. For fixed labels there is
also an explicit pair with the grid boundary of Proposition~\ref{prop:feng}.
\end{cor}
\begin{proof}
Use $G_S$ for the first task. For the second choose $U$ by
Theorems~\ref{thm:real} and~\ref{thm:grid} at
$w=\lfloor N/(1+\log N)^2\rfloor$.
Both errors approach one in probability, so a deterministic
sequence with both limits exists by choosing a vanishing tolerance
sufficiently slowly. Monotonicity covers every indicated smaller
width. Apply Theorems~\ref{thm:scalar} and~\ref{thm:transfer}.
For fixed labels choose $G_I$ instead.
\end{proof}
The scalar claim is equality of the specified Grams. It does not
assert equality of the scalar observation curves at all ranks.

\clearpage
\section{An explicit family that survives relabeling}\label{sec:explicit}
For the construction let $D=2^n$, $n\ge1$, $d=D^2$ and $N=d^2$.
Each of the four indices has two coordinates in $G=\mathbb F_2^n$.
Addition in $G$ is bitwise XOR. Use input indices $(a,b),(c,e)$
and output indices $(t,\alpha),(s,\beta)$. Define the real matrix
\begin{equation}\label{eq:bell}
 \boxed{\displaystyle
 U_{(a,b)(c,e),(t,\alpha)(s,\beta)}
 =D^{-1}\mathbf1_{\{a+c=s,\ b+e=t\}}
                 (-1)^{c\cdot\beta+b\cdot\alpha}.}
\end{equation}
One entry takes $O(n)$ bit operations to compute. There is no search.
For fixed $(s,t)$ the $d$ choices of $(\alpha,\beta)$ give
orthonormal Walsh characters on $(b,c)$ with a common support.
Different shifts have disjoint supports. Thus $U$ is orthogonal.
Every output reshapes into a signed permutation matrix divided by
$\sqrt d$. This is a real instance of a maximally entangled basis
from the shift-and-multiply construction \cite{werner}.

\lead{A four-dimensional input block.}
For $D=2$ the zero-shift, zero-character output is
$(x_{00}y_{00}+x_{01}y_{01}+x_{10}y_{10}+x_{11}y_{11})/2$.
The remaining columns change the signs or shift the $y$ indices.
There are sixteen outputs. Even after reassigning them optimally
to the network, two channels retain exactly half the total energy.

\begin{theorem}[Exact full-input curve]\label{thm:explicit}
For \eqref{eq:bell}, even with arbitrary output permutations,
linear input mixing and a free bias,
\[
 \boxed{J_U(2d,w)=\min_{m+v\le w}\real^\Pi(U;m,v)
                =(1-w/d)_+.}
\]
The minimum is attained with fixed labels, unmodified inputs and
only the second route. At every reading budget the retained
fraction is at most $\min\{H(k),w/d\}$.
\end{theorem}
\begin{proof}
Identify centered quadratic functions of the standard normal
$z=(x,y)$ with symmetric matrices by the isometry
$M\mapsto(z^\top Mz-\tr M)/\sqrt2$. The isometry follows from
the Gaussian fourth moment. The target column corresponding to a
reshaped matrix $B$ has matrix
\[
 M_B=2^{-1/2}\begin{pmatrix}0&B\\ B^\top&0\end{pmatrix},
 \qquad M_B^2=I_{2d}/(2d).
\]
These matrices are orthonormal. A bias can remove the mean of
each predictor, so we compare only the centered quadratic parts.
Work in the network's output order, permuting the targets.

\clearpage
\lead{A shared factor on each line.}
Fix the second output index. Along this line of $d$ columns, all
$v$ second-route products have their first linear factor in a
common subspace $E$ of dimension at most $v$, even after applying
the learned input map. With $P_E$ its projection and $Q=I-P_E$,
all these centered products belong to the matrix space
$\mathcal V_E=\{M=M^\top:QMQ=0\}$. The orthogonal projection
onto its complement sends $M$ to $QMQ$. Each target spends at
most $v/d$ of its energy in $\mathcal V_E$, since
\begin{align*}
 1-\norm{QM_BQ}_F^2
 &=2\norm{P_E M_B}_F^2-\norm{P_E M_B P_E}_F^2\\
 &\le 2\tr(P_E M_B^2)=\dim(E)/d .
\end{align*}
Fixing the first output index gives the same statement using the
other linear factors.

\lead{Charging the first route after projection.}
The first route uses at most $m$ common centered quadratics.
Project their span onto $\mathcal V_E^\perp$ and call the resulting
space $\mathcal A$. Every fitted column on the line belongs to
$\mathcal V_E\oplus\mathcal A$. Bessel's inequality for the $d$
distinct target columns bounds their total energy in $\mathcal A$
by $m$. Hence the whole line retains at most $v+m$ out of $d$.
This step allows cancellation between the routes. Bounding the
two fitted summands separately would not control such cancellation.
Sum the disjoint lines and apply the observation ceiling.

\lead{Attainment.}
Output $((t,\alpha),(s,\beta))$ is
\begin{equation}\label{eq:channels}
 \frac1D\sum_{b,c\in G}
  \big[(-1)^{c\cdot\beta}x_{s+c,b}\big]\,
  \big[(-1)^{b\cdot\alpha}y_{c,t+b}\big].
\end{equation}
Each summand is one second-route channel. For every output these
$d$ products are orthogonal and have equal energy after scaling.
Keep any $\min(w,d)$ channels. This attains the upper bound.
\end{proof}

For any fixed $0<\eta<1$, the least width retaining at least $\eta$
is exactly $\lceil\eta d\rceil$. The swap $S$ costs one channel
and agrees with $U$ at \emph{every} unrestricted observation.
The explicit width is linear in $d$. The typical width in
Theorem~\ref{thm:real} is quadratic.

\clearpage
\begin{cor}[Joint budgets without randomness]\label{cor:explicitjoint}
For $0\le k\le2d$ and $w\ge1$ the family \eqref{eq:bell} satisfies
\[
 \frac16\min\{H(k),w/d\}\le 1-J_U(k,w)
                    \le\min\{H(k),w/d\}.
\]
Both inequalities also apply without free permutations.
If $k\le D$ then $J_U(k,1)=\obs(k)$.
For $1\le w\le d$, $k\ge2D\lceil\sqrt w\rceil$ suffices to
retain exactly $w/d$.
\end{cor}
\begin{proof}
For $k\le D$ take $k$ orthonormal readings of the form
$(x_{a,0}+y_{0,a})/\sqrt2$ for distinct $a$.
The two halves of the orthogonally projected input are supported
on $b=0$ and $c=0$, respectively. Thus \eqref{eq:channels} on
these halves needs only the channel $(0,0)$. Subtract the constant
conditional covariance term as in Theorem~\ref{thm:joint}. These
readings attain the observation optimum. For the last assertion
read all $x$ coordinates in $\lceil\sqrt w\rceil$ groups indexed
by $b$, and all $y$ coordinates in that many groups indexed by
$c$. Keep any $w$ pairs of these groups in \eqref{eq:channels}.

For $D<k<2D$, use the first construction with $D$ readings.
Its retention $H(D)$ is at least $H(k)/4$. For $k\ge2D$, let
$p=\lfloor k/(2D)\rfloor$. Reading $p$ groups on each side
retains $\min(w,p^2)/d$. Since $p\ge k/(4D)$,
\[
 \frac{p^2}{d}\ge\frac{k^2}{16d^2}
 \ge \frac{H(k)}6,
\]
where $\min(k,2d-k)\le k$ and $k\ge4$. Apply
Theorem~\ref{thm:explicit} for the upper bound.
\end{proof}

\lead{Three scales at full observation.}
For a fixed positive fraction of retained energy, $S$, the explicit
family and a typical orthogonal mixing cost respectively
$1,\Theta(d),\Theta(d^2)$ channels. Their entire input Gram matrices
and all unrestricted observation losses agree. Even the explicit
model can be easy at low reading budgets: at $k=D$ a single channel
already captures the information accessible to the best decoder.

\clearpage
\subsection{Mixing the masks in the scalar task}
Section~\ref{sec:share} permits independent permutations within masks.
We enlarge that permission. Put $R=Q^{r-1}$, the number of masks
for one label. The valid columns form a $dR$ by $dR$ array, with
$R^2$ copies of each of the $d^2$ target columns. Allow an arbitrary
permutation of this entire array after producing the scores,
including movement between different mask pairs. Invalid strings
remain fixed for now. Width still counts only products.

\begin{lemma}[Balancing a repeated label]\label{lem:assign}
For $h^2$ marked cells of a rectangular array, each cell can distribute
unit weight between its row and column so no line receives more
than $h/2$. If $h$ is even each cell can choose just one line.
\end{lemma}
\begin{proof}
Any subset of $a$ marks meets $u$ rows and $v$ columns with
$a\le uv$, so $2a\le h(u+v)$ since $\sqrt a\le h$.
For even $h$, give each line $h/2$ seats. Match each mark to a seat
on either incident line. The displayed bound is Hall's condition
\cite{hall}. For odd $h$ duplicate every mark, give each line
$h$ seats and divide the resulting assignment by two. Any set
of copies above $a$ distinct marks has size at most $2a$.
\end{proof}

\begin{theorem}[Explicit scalar separation]\label{thm:globalscalar}
For every $r\ge1$ the scalar pair $G_S,G_U$ of \eqref{eq:lift}
with $U$ from \eqref{eq:bell} has identical $R_s$ for all $s\le r$.
With arbitrary permutations of all valid columns, the minimum real
squared errors at total width $w\ge1$ are exactly
\[
                  0\qquad\text{and}\qquad (1-w/d)_+ .
\]
\end{theorem}
\begin{proof}
Equality of the interaction matrices follows from
Theorem~\ref{thm:scalar}. Work with the unscaled coefficient
columns: divide the sum of their squared errors by $d^2R^2$ at
the end. Ignore invalid strings for a lower bound on error.
Apply Lemma~\ref{lem:assign} separately to each target label with
$h=R$. Thus each line carries at most $R/2$ copies by weight of
each individual target.

\clearpage
On a line, the second-route products again share one factor space
of dimension at most $v$. Each unit target spends at most $v/d$
of its energy in the associated matrix space. In the orthogonal
complement the first route contributes at most $mR/2$ in weighted
energy by Bessel's inequality with multiplicities. In detail, if
$P$ projects onto the residual first-route span on this line and
$\omega_j$ is the total assigned weight of label $j$, then
\[
 \sum_j\omega_j\norm{PM_j}_F^2\le
          (R/2)\sum_j\norm{PM_j}_F^2\le mR/2.
\]
Sum over all $2dR$ lines. Each cell's weights sum to one, so the
retained fraction is at most $v/d+(2dR)(mR/2)/(d^2R^2)=w/d$.
The fixed-label constructions in Theorems~\ref{thm:explicit}
and~\ref{thm:transfer} attain both optima.
\end{proof}

\begin{cor}[Even if padding can move]\label{cor:padding}
If all string pairs, including invalid ones, can be permuted freely,
the real error for $G_U$ is at least $(1-w/D)_+$.
Thus for $w=o(\sqrt d)$ the error tends to one even with this
additional permission. The easy task remains exact.
\end{cor}
\begin{proof}
Ignore the zeros in the target after pulling back the permutation.
Split the remaining multiset into $R^2$ lists of all $d^2$ distinct
labels, then partition each list into groups of $D$.
In a given group the first factors of all second-route terms span
at most $Dv$ dimensions, without any common line assumption.
Their associated matrix space therefore captures at most $Dv/d$
per target. The remaining first-route span captures at most $m$
in total over the $D$ orthonormal targets. Divide by $D$ and
average the groups, giving $Dv/d+m/D=w/D$.
\end{proof}

\lead{Deterministic specification.}
For \eqref{eq:lift} one may choose the first prime above $\max(d,L)$,
the first $L$ field elements as evaluation points and lexicographic
labels. The output table of \eqref{eq:bell} and the masks are
specified for every $n,r$ without sampling any orthogonal matrix.
The extra coordinates in this lift are part of its input model.

\clearpage
\section{A deterministic construction at quadratic width}\label{sec:det}
The Walsh family has a $d$-channel implementation. No lower bound
can force it to cost $d^2$. We now build different targets. We
distinguish two computational properties. The Walsh formula gives
individual entries quickly. The construction below generates a
short rational description deterministically but takes exponential
time to find it. It uses no Haar distribution, no random bits and
no optimization oracle over the network parameters.

\begin{theorem}[Deterministic rational targets]\label{thm:det}
For every $d\ge2$, with $N=d^2$, a deterministic algorithm outputs
$U_d\in SO(N,\mathbb Q)$ with entries of polynomial bit length,
in at most $\exp(O(N^2))$ bit operations. For an absolute constant
$C$, simultaneously for $0\le k\le2d$ and $1\le w\le N$,
\[
 1-J_{U_d}(k,w)\le
       \min\{H(k),\, C(w+\log N)/N\}.
\]
Every column reshaped as a $d$ by $d$ matrix $B$ satisfies
$\norm B_{\rm op}^2\le C/d$. Hence for any fixed positive improvement
over zero less than one, the real full-input width is $\Theta(N)$
even with learned input mixing and arbitrary output relabeling.
\end{theorem}

The proof has three ingredients. A finite average of small rational
rotations controls high moments of any one linear functional.
An inverse moment matrix controls every direction in a polynomial
image at once. We then choose the rotations one at a time by exact
rational comparisons. Only the last step produces the target.

\subsection{A finite average of rational rotations}
Write $M=N^2$ and $z=\operatorname{vec}(U)/\sqrt N$ for a unit
vector in $\R^M$. Since $\sqrt N=d$, rationality is preserved.
Let $K$ average left multiplication of $U$ over all coordinate
planes and both signs of the rotation with
\[
 h=(4N^3)^{-1},\qquad c=\frac{1-h^2}{1+h^2},\qquad
 s=\frac{2h}{1+h^2},\qquad
 \gamma=\frac{2(1-c)}{N},\quad L=\lceil2N/\gamma\rceil .
\]
Thus $(Kf)(z)$ is the average of $f$ at the $N(N-1)$ successors.
Write $\mathcal L f=(K^L f)(\operatorname{vec}(I)/d)$.
This is a finite average, defined even if the reachable matrices
form a very sparse subset of the orthogonal group.

\clearpage
\begin{lemma}[Directional moments]\label{lem:walk}
For any unit $v\in\R^M$ and integer $1\le t\le M$,
\[
 \mathcal L\,\inner{v}{z}^{2t}\le
                 2(64t/M)^t .
\]
\end{lemma}
\begin{proof}
Reshape $v$ as $V$ and write $f=\inner{v}{z}$. For one successor
write $\Delta=f_{\rm next}-f$. In plane $(i,j)$ the increment is
$(c-1)a_{ij}\pm s b_{ij}$, where, writing $W=VU^\top/d$,
\[
 a_{ij}=W_{ii}+W_{jj},\qquad b_{ij}=W_{ij}-W_{ji}.
\]
We have $\tr W=f$, $\norm W_F^2=1/N$, and
\[
 \sum_{i<j}a_{ij}^2\le 2(N-1)/N,\qquad
 \sum_{i<j}b_{ij}^2\le 2/N.
\]
Averaging over the planes and signs gives
$\E\Delta=-\gamma f$ and, using $s^2\le2(1-c)$,
\[
 \frac{\E\Delta^2}{\gamma}
 \le \frac{2(1-c)}{N}+\frac4{N(N-1)}
 \le \frac9M .
\]
For the rotation $G$, $\lvert\Delta\rvert\le\|G-I\|_{\rm op}
=2h/\sqrt{1+h^2}\le2h$. For $t\le N^2$,
$(|f|+2h)^{2t-2}\le e\max(|f|,1/N)^{2t-2}$.
Taylor's formula through first order with the second derivative
bounded along the interval therefore yields
\[
 K f^{2t}\le (1-2t\gamma) f^{2t}
    + 64 t^2\gamma M^{-1}\max(|f|,1/N)^{2t-2}.
\]
Put $a=64t/M$. For $f^2\ge a$ the last term is at most
$t\gamma f^{2t}$. Otherwise it is at most $t\gamma a^t$.
In either case
$K f^{2t}\le(1-t\gamma) f^{2t}+t\gamma a^t$.
Here $0<t\gamma<1$. Positivity of $K$ allows iteration from $|f|\le1$, which gives at most
$a^t+\exp(-2Nt)\le2a^t$.
\end{proof}

The walk is related to coordinate-plane walks on rotations
\cite{kac}. We need only this finite directional bound. A discrete
walk cannot converge to continuous Haar measure in total variation
at a finite step.

\clearpage
\subsection{One certificate for a whole polynomial family}
Let $\mathcal D$ be the normalized nonzero outputs of a union of
$B$ polynomial maps, each of degree at most four from $\R^p$ to
$\R^M$. Their coefficients are rational. For a positive integer
$t$, write $\mathcal S$ for the span of the powers $v^{\otimes t}$
of all $v\in\mathcal D$. Normalization does not change this span.
Expanding the unnormalized tensor powers into parameter monomials
shows that
\[
 \dim\mathcal S\le B\binom{p+4t}{p}.
\]
In fact the coefficient vectors span exactly $\mathcal S$:
a linear functional annihilates all evaluations precisely when
the resulting polynomial is identically zero.

\begin{lemma}[Regularized evaluation bound]\label{lem:christ}
For $t\le M$ one can form a nonnegative rational polynomial $F$
of degree $2t$ such that $\mathcal L F\le\dim\mathcal S$ and
simultaneously
\[
 |\inner v z|^{2t}\le 3(64t/M)^t F(z)
              \qquad (v\in\mathcal D).
\]
\end{lemma}
\begin{proof}
Let $\mathsf A$ have independent rational columns spanning
$\mathcal S$. Use the ordinary tensor inner product and write
\[
 u(z)=\mathsf A^\top z^{\otimes t},\qquad
 G=\mathcal L(uu^\top),\quad
 H=G+M^{-t}\mathsf A^\top\mathsf A,\qquad
 F(z)=u(z)^\top H^{-1}u(z).
\]
Set $F=0$ for the empty span. Otherwise $H$ is positive definite.
The trace identity $\mathcal L F=\tr(H^{-1}G)\le\dim\mathcal S$
follows from $G\preceq H$. If $v^{\otimes t}=\mathsf A x$ then
\[
 |\inner v z|^{2t}\le F(z)x^\top Hx
     = F(z)\big(\mathcal L|\inner v z|^{2t}+M^{-t}\big).
\]
Apply Lemma~\ref{lem:walk}. This regularized Christoffel
estimate \cite{christ} avoids any assumption on the conditioning
of the polynomial parameterization.
\end{proof}

All bases below can be fixed by taking the first independent
columns in lexicographic order. The final evaluation polynomial
is independent of this basis choice.

\clearpage
\subsection{Choosing one sequence of rotations}
\begin{proof}[Proof of Theorem~\ref{thm:det}]
For each width $w$ use the mixed coefficients in the proof of
Theorem~\ref{thm:joint}, before the rank constraint on the input
map is imposed. There are $p=2Nw+4N$ parameters and
$B=(w+1)N!$ maps, including every output permutation. Pad unused
channels with zeros. These maps have degree at most four.
Include one further family of directions, the unit rank-one
matrices supported in any one reshaped output column. These come
from $B=N$ maps $(a,b)\mapsto ab^\top$ in the specified column,
with $p=2d$.

For each family take $t=p+\lceil\log_2 B\rceil$.
If $t>M$, omit the family, since a squared correlation is at
most $1<t/M$. Otherwise
$\dim\mathcal S\le 2^t 2^{p+4t}\le 2^{6t}$.
With one polynomial from Lemma~\ref{lem:christ} per retained
family form the potential
\[
       \Phi(z)=\sum_{\rm families}2^{-8t} F(z).
\]
We have $\mathcal L\Phi\le\sum 2^{-2t}\le1$:
there are at most $N+1$ terms and $t\ge2d$.

Start at $U=I$. With $j$ steps remaining choose a successor
minimizing $(K^{j-1}\Phi)(z_{\rm next})$, breaking ties by
increasing plane indices and then negative sign first. The minimum
is at most the current $K^j\Phi$ by averaging. After $L$ steps,
$\Phi(z)\le1$ deterministically. This is the method of conditional
expectations, applied to an explicitly computable potential
\cite{wx}. Nonnegativity bounds every $F(z)$ by $2^{8t}$,
so for each family
\[
               \sup_{v\in\mathcal D}|\inner v z|^2
                    \le 3\cdot 64\cdot 2^8\, t/M .
\]
For the network families, $t=O(N(w+\log N))$. Projection onto
mixed products followed by optimization over a scalar multiple
shows that retention is bounded by this squared correlation, as
in Section~\ref{sec:joint}. For the last family, $t=O(d)$ and
the supremum equals $\max_B\norm B_{\rm op}^2/N$ over reshaped
columns. Multiplying by $N$ gives the stated spectral bound.

\clearpage
\lead{Bit complexity.}
We specify how to carry out the comparisons without storing a
tree of walks. The number of steps is $O(N^8)$ and each rotation
has a common denominator $16N^6+1$. Thus the final entries have
$O(N^8\log N)$ bits. The rotation list is also a polynomial-length
description.

Use symmetric tensor coordinates indexed by multiplicity vectors
of sum $t$ in $M$ positions. Store the common entry of all ordered
words of each type. Inner products then have diagonal weights
$t!/\prod_i\alpha_i!$. The number of types, the number of parameter
monomials and the number of monomials of degree at most $2M$ in
$z$ are each $\exp(O(M))$. The map lists fit the same bound.
Thus coefficient extraction, rational elimination for $\mathsf A$,
and applying $K$ by polynomial substitution take $\exp(O(M))$
arithmetic operations. For $G$, first iterate $K$ on the monomials
through degree $2t$ and evaluate at the initial point. After forming
$\Phi$, keep the coefficient vectors of $K^j\Phi$ for all remaining
lengths $j$.

These are also single-exponential bit bounds. Before matrix inversion
the coefficients have polynomial bit length: powers of the original
integer maps have polynomial degree and the walk uses at each step
a common denominator dividing $N(N-1)(16N^6+1)^{2M}$. The number
of steps is polynomial. Clearing denominators and using the minor
bound for determinants gives at most $\exp(O(M))$ bits per entry
in rational elimination and inversion. A common denominator for
the resulting potential still has at most this many bits by taking
the product over its coefficients. Subsequent substitutions are
linear and add only polynomially many bits at each step, using
the common denominator above. Exact arithmetic therefore costs
$\exp(O(M))$ bit operations overall.

For any fixed improvement, the correlation bound forces width
$\Omega(N)$ for large $N$. The first route can return the full
table using $N$ channels.
\end{proof}

\lead{Meaning of deterministic here.}
The output is rational and uniquely specified, and one can apply
the stored rotations efficiently once found. Constructing this list
takes up to $\exp(O(d^4))$ bit operations. This is not a
polynomial-time explicit tensor family in the usual complexity
theory sense. Finding such a family at quadratic width remains open.

\clearpage
\markboth{Pricing two budgets}{Pricing two budgets}
\section*{How often should a reader run?}
Let $d\ge2$. Choose integer budgets $(k,w)$ before seeing an input.
A draw costs $k$ readings and $w$ channels and earns the gain
$1-J_U(k,w)$. Permit shutdown at $(0,0)$ with zero gain. Write
$\overline G$ for the supremum of expected gain under mean limits
$\bar k,\bar w$ in the original budget ranges, now including zero.
Set
\[
  u=\bar k/(2d),\qquad
  w_*=\min\{w:J_U(2d,w)=0\}.
\]
The definition allows arbitrarily good fits. Theorem~\ref{thm:joint}
ensures $w_*\le N$.

\lead{The exact price of reaching the measurement bound.}
For every orthogonal target,
\[
 \min\{u,\bar w/w_*\}\le\overline G\le u,\qquad
 \boxed{\ \overline G=u\quad\Longleftrightarrow\quad
                     \bar w\ge u w_*.\ }
\]
Indeed run the full reader with probability $\min\{u,\bar w/w_*\}$
and shut down otherwise. Conversely every action has gain at most
$H(k)\le k/(2d)$ by Theorem~\ref{thm:obs}. The difference multiplied
by $4d^2$ is $k(2d-1-k)$ for $k\le d$ and $(k-1)(2d-k)$ for $k>d$.
Thus every intermediate rank loses strictly. Maximizing over the
finite budget pairs with their supremal gains is a compact linear
program. If it reaches $u$, the rank must be $2d$ with probability
$u$ and zero otherwise, and every full-rank action in its support
must have width at least $w_*$. Approximating the finitely many
supremal gains proves the assertion even without an exact optimizer.
\hfill$\square$

\lead{The role of the target.}
For the swap $S$, $w_*=1$. For the rational family of
Theorem~\ref{thm:det}, $w_*\ge N/C-\log N$ and averaging its
inequality gives
\[
 \min\{u,\bar w/N\}\le\overline G
 \le \min\{u,C(\bar w+\log N)/N\}.
\]
In particular the two sides agree up to absolute factors for
$\bar w\ge\log N$. With $\bar k=1$ and $\bar w=N/(2d)$, every
target earns $1/(2d)$ in the mean model. Even unlimited width
cannot raise the gain under a hard one-reading cap above
$H(1)=1/(2d^2)$. The factor $d$ comes solely from permitting
occasional access to the entire input.

\clearpage
\section{Relation to earlier work and limits}
\lead{Measurement and transmission.}
Gradient-based reduction \cite{zahm} and T2 \cite{indices} allow arbitrary
decoding. T1 \cite{multitask} rounds shared measurements. Here every vector
target has the same loss at each projection. We vary coefficients
under a fixed Gaussian law. Feng \cite[Section~13.4]{feng} varies
a coupling at fixed marginals.

\lead{Where arithmetic tensor geometry enters.}
Theorem~\ref{thm:transfer} transports Feng's fixed-label example
\cite[Sections~14--15]{feng}, which uses the arithmetic comparison
\cite{atg} and crossing construction \cite{euclid}. The typical-target
bounds use Haar measure, covering and residue counts independently.

\lead{Network geometry and assignment.}
Cohen and Shashua \cite{cohen} study separation rank across a
partition. Rossman and Zhu \cite{pt} already treat exact sums on
different cuts. Here approximation must survive a choice of output
permutation and learned readings. In contrast to Gaussian assignment
fields \cite{assign}, Theorem~\ref{thm:joint} requires orthogonal target
rows and network-generated columns.

\lead{Methods.}
For covering numbers of polynomial images see Zhang and Kileel
\cite{zk}. The packing argument uses the familiar rank bound for
entrywise powers \cite{alon}. For linear statistics of Haar matrices
see \cite{meckes}. The share vectors adapt polynomial quantum secret
sharing \cite{cleve} and its relation to reduced states \cite{helwig}.
The point of the two separate strings in \eqref{eq:lift} is to
preserve each allowed cut in both directions, even when the
approximant uses unrelated entries outside the code.

\lead{Explicit targets.}
Werner's shift-and-multiply bases \cite{werner} supply the
orthogonal family in Section~\ref{sec:explicit}. The equal singular
values behind its projection estimate are familiar from Schmidt
number bounds \cite{terhal}. Our argument charges the first route
after removing the subspace of shared factors on a line, and uses
Hall's theorem \cite{hall} to balance repeated labels across lines.

\lead{Deterministic selection and open questions.}
Section~\ref{sec:det} combines rotation averaging, regularized
evaluation \cite{christ} and conditional expectations \cite{wx}.
Can we generate targets at quadratic width in polynomial time?
Can we remove $1+b$ from the modular width bound at logarithmic
precision? For the arithmetic cost see T4~\cite[Sections~4--6
and Appendices~A--C]{arithmetic}. A transfer to attention layers would
require a simulation respecting normalization and nonlinearities.
The scripts \texttt{verify.py}, \texttt{verify\_explicit.py} and \texttt{verify\_deterministic.py} test finite examples.

\clearpage
\markboth{References}{References}
\newcommand{\arx}[2]{\href{https://arxiv.org/abs/#1}{#2}. arXiv:#1.}

\end{document}